\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,booktabs,microtype,xcolor}
\usepackage[width=151mm,height=231mm,headheight=14pt,headsep=8mm,footskip=11mm]{geometry}
\usepackage[unicode,bookmarksopen=true]{hyperref}
\definecolor{ink}{HTML}{163C54}
\definecolor{sea}{HTML}{006864}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=sea,urlcolor=sea,
pdfauthor={Rui Hao},pdfsubject={Complex Geometry of Integers LII (CGI 1.0)}}
\numberwithin{equation}{section}
\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{remark}

\newcommand{\Q}{\mathbb Q}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\N}{\mathbb N}
\newcommand{\ii}{\mathrm i}
\newcommand{\ee}{\mathrm e}
\newcommand{\T}{\mathbb T}
\newcommand{\E}{\mathbb E}

\newtheorem{ex}[thm]{Example}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\hx}[1]{\href{https://hexagonmath.org/#1}{Hexagon #1}}
\usepackage{tikz}
\newcommand{\fr}[1]{\{#1\}}
\newcommand{\fl}[1]{\lfloor #1\rfloor}
\newcommand{\ceil}[1]{\lceil #1\rceil}

\newcommand{\Span}{\operatorname{span}_{\Q}}

\hypersetup{pdftitle={What Iterated Floors Remember under Divisor Weights}}
\title[Iterated floors under divisor weights]{What iterated floors remember\\ under divisor weights}
\author{Rui Hao}
\date{}
\dedicatory{\upshape This is the fifty-second paper in the series \emph{Complex Geometry of Integers}.}
\keywords{Iterated floors, divisor weights, rational base expansions, equidistribution, distance distributions}
\begin{document}
\begin{abstract}
We iterate $m\mapsto\lfloor xm\rfloor$ and retain the successive fractional
parts. We give the starting integer $n$ weight $\tau(n)-2$ for $n\ge2$.
For a reduced rational multiplier the distribution at depth $k$ determines
the numerator modulo $q^{k-1}$ when the denominator $q$ has at least
two distinct prime divisors. For a prime power denominator it loses the
numerator at every depth. At any prescribed equal mesh we construct a quadratic
irrational whose bin indices are independent and uniform at every depth.
For the binary mesh, refining each half into quarters separates this
irrational from $\pi$ in just two steps. With exact remainders, the
collision exponents across depths determine the algebraic degree, taken
as infinite for transcendental multipliers. The singular terms of a
distance integral distinguish atoms, segments and area. We derive these conclusions from a single weighted
distribution on a finite union of tori.
\end{abstract}
\maketitle

\section{Halves and quarters}\label{sec:start}

Start with a positive integer $n$. At a fixed real multiplier $x>0$ put
\begin{equation}\label{iteration}
 m_0=n,\qquad m_j=\fl{x m_{j-1}},\qquad u_j=xm_{j-1}-m_j.
\end{equation}
Compare the quadratic irrational $x_2=(1+\sqrt{17})/4$ with $\pi$.
Record only the half of $[0,1)$ containing each remainder $u_j$.
For either multiplier, every binary word of any fixed length $k$ has
limiting probability $2^{-k}$. Now divide each half in two and retain
only the first two observations. The lower left cell separates the
multipliers (Figure~\ref{fig:two}).
\begin{center}
\begin{tabular}{@{}lcc@{}}
\toprule
Event & $x_2$ & $\pi$\\
\midrule
Both remainders in $[0,1/2)$ & $1/4$ & $1/4$\\
Both remainders in $[0,1/4)$ & $0$ & $1/16$\\
\bottomrule
\end{tabular}
\end{center}
These limits hold both for uniform sampling of $n$ and for the divisor
weights defined below. For $x=x_2$, the identity $2x^2-x-2=0$ gives
\[
 2(u_1/x+u_2)=2n+m_1-2m_2\in\Z .
\]
Since $x>1$ is irrational, $u_1>0$. If both remainders were below $1/4$,
the displayed integer would lie strictly between zero and one.
For $\pi$ the limiting pair is uniform on the unit square, so the
probability equals the cell area. For $x_2$ the two possible next
remainders, conditional on the preceding exact record, are equally
likely and half a unit apart. Each half therefore receives one choice.
Theorems~\ref{degrees} and~\ref{mesh} prove these assertions at all depths.

For $n\ge2$ write $\beta(n)=\tau(n)-2$, where $\tau(n)$ counts positive
divisors. Set $\beta(0)=\beta(\pm1)=0$ and extend evenly. Let
$W_N=\sum_{n=1}^N\beta(n)$. We sample $1\le n\le N$ with probability
$\beta(n)/W_N$ for $N\ge4$, or with probability $1/N$ for comparison.
Write $\nu_k^\beta$ and $\nu_k^1$ for the respective limiting laws of
$(u_1,\ldots,u_k)$. We use $\fr{y}=y-\fl{y}$ for the fractional part. The multiplier is fixed. The sample bound tends to
infinity before we vary the length or the resolution. The record
discards $n$ and all the quotients $m_j$.

\subsection{Two fractions and two words}
For $x=p/q$ in lowest terms the digits $h_j=qu_j$ lie in
$\{0,\ldots,q-1\}$. Consider the two words $(3,1)$ and $(3,2)$ when
$q=6$. Here are their limiting masses.
\begin{center}
\begin{tabular}{@{}lcc@{}}
\toprule
Sampling rule & $(3,1)$ & $(3,2)$\\
\midrule
Uniform, $x=1/6$ or $5/6$ & $1/36$ & $1/36$\\
Divisor weights, $x=1/6$ & $42/1296$ & $24/1296$\\
Divisor weights, $x=5/6$ & $24/1296$ & $42/1296$\\
\bottomrule
\end{tabular}
\end{center}
Uniform sampling gives every two-digit word the same mass. With
divisor weights the numerator permutes the first digits without
changing their masses. The second digit can detect that permutation.

Theorem~\ref{rational} explains the second table. Theorems~\ref{degrees}
and~\ref{mesh} compare exact and binned remainders. Theorem~\ref{distance}
detects dimension through an integral of two independent records.

\subsection{The original integer marks}
We describe the geometric observation giving both the weight and the
bins. The rest of the paper can equally well start from \eqref{iteration}.
On $\C\setminus\Z$ take $M=840$ and
\[
 A(z)=\frac{\pi}{M}\cot\frac{\pi(z-1)}M,\qquad
 B(z)=\sum_{n\ge2}\beta(n)\left(\frac1{z-n}+\frac1{z+n}\right).
\]
This is the paired divisor kernel of~\cite[Section 1.1]{Intro}.
The series converges normally off its poles since
$\sum_{n\ge2}\beta(n)n^{-2}=(\zeta(2)-1)^2$. We use the real-axis
triangular system
\begin{equation}\label{conn}
 2\pi\ii\,Y'=
 \begin{pmatrix}
 0&A(z)&0\\
 0&-B(z-h)&B(z)\\
 0&0&-B(z-h)-B(z+h)
 \end{pmatrix}Y,\qquad h\in\{4,5\}.
\end{equation}
An integer with zero residue remains a mark. A small positive loop at $a$,
reached and left along the same bridge, has diagonal multipliers
\[
 1,\qquad \exp(-\beta(a-h)),\qquad
 \exp\big(-\beta(a-h)-\beta(a+h)\big).
\]
Indeed the diagonal equations of a triangular fundamental matrix integrate
separately. Transport along the bridge preserves the spectrum and the
last diagonal entry. At $a=n+4$, $h=4$, the negative logarithm of the
middle eigenvalue in decreasing order, with multiplicities, is $\beta(n)$.

\begin{prop}\label{counter}
With a nonzero third component in each block, cumulative negative log
changes in its modulus give a strictly increasing integer counter $F$.
Normalize $F(0)=0$. Scanning from $1/2$ to the two sides of $t>0$ gives
$F(\ceil{t}-1)$ and $F(\fl t)$, respectively. Moreover, uniformly for
$0\le x\le B_0$ and positive integers $a$,
\[
 \frac{F(\fl{2ax})-2F(\fl{ax})}{8a\log 2}=x+O_{B_0}(a^{-1/2}).
\]
\end{prop}
\begin{proof}
Concatenate the based loops at the marks encountered, in order. Both
terminal values mean one-sided limits, with no path through a mark.
For $j\ge1$,
\[
 F(j)-F(j-1)=\sum_{h=4,5}\big(\beta(j-h)+\beta(j+h)\big)\ge1.
\]
For even $j$ use $j+4$, and for odd $j$ use $j+5$. The chosen integer
is even and at least four. The two terminal loop counts now give the
stated readings.

Counting lattice points below a hyperbola gives
$\sum_{n\le y}\tau(n)=2\sum_{a\le\sqrt y}\fl{y/a}-\fl{\sqrt y}^{\,2}
=y\log y+(2\gamma-1)y+O(\sqrt y)$ for $y\ge1$.
Subtracting two per term changes the linear coefficient to $2\gamma-3$.
Each of the four fixed shifts costs $O(\sqrt{1+y})$ at the ends, by
$\tau(n)\le2\sqrt n$. Thus for $y\ge0$, with $0\log 0=0$,
\[
 F(\fl y)=4y\log y+4(2\gamma-3)y+O(\sqrt{1+y}).
\]
Taking the difference cancels the linear term.
\end{proof}

In particular the first multiplier $a$ at which the two readings differ
for $t=ax$ is the denominator of a positive rational $x$. That experiment
also gives its numerator. In \eqref{iteration} the right reading gives
$m_j$ and a second one gives
\[
 \fl{L u_j}=\fl{L m_{j-1}x}-L m_j,\qquad L\in\N.
\]
Zero is absorbing. These operations use labelled integer marks. The
subsequent loss of the labels is essential to the examples below.

\subsection{Earlier results}
Fraenkel~\cite[Theorem 1]{Fra} related integer polynomial equations
to identities for iterated floors. Vladimirov~\cite[Section 4.4,
Theorem 9]{Vlad} proved independence and uniformity of quantization
errors under iterative nonresonance. In one dimension this covers the
unweighted transcendental case. The suffix correspondence in rational
base expansions~\cite[Proposition 10]{AFS} gives the residue coding
below for $p<q$, with the roles of the two base integers interchanged.
The scalar Fourier limits used here are classical. See
Abercrombie~\cite[Lemmas 2.2--2.3]{Aber} and Cuny and
Weber~\cite[Lemma 5.1]{CW}. We include proofs to specify the sampling
law. Our comparisons concern the effect of the weights on the ordered
digits and the information lost under a prescribed observation.

\section{The distribution before and after taking floors}\label{sec:law}
Write $e(t)=\exp(2\pi\ii t)$, $\T=\R/\Z$, and represent each circle
coordinate in $[0,1)$. For a fixed $k$ let
\[
 \omega=(x,x^2,\ldots,x^k),\quad H=\overline{\Z\omega}\subset\T^k,\quad
 G_k=\Z+\sum_{j=1}^k\Z x^j,\quad G_k\cap\Q=b_k^{-1}\Z .
\]
The last subgroup is finitely generated and contains $1$, so $b_k$ is a
positive integer. Put $r_k=\dim_\Q\Span(1,x,\ldots,x^k)-1$.

\begin{lem}\label{scalar}
The weighted mean of $e(n\alpha)$ tends to $1/q$ for a reduced
$\alpha=p/q$ and to zero for irrational $\alpha$.
\end{lem}
\begin{proof}
Replacing $\beta$ by $\tau$ changes the numerator and denominator by
$O(N)$. The denominator is $N\log N+O(N)$. Write the numerator as
$\sum_{a\le N}\sum_{c\le N/a}e(ac\alpha)$. For reduced $p/q$ the rows
with $q\mid a$ contribute $(N/q)\log N+O_q(N)$, and the other rows
contribute $O_q(N)$ in total. For irrational $\alpha$ fix $J$ and choose
$0<2\delta<\min_{1\le j\le J}\|j\alpha\|_{\T}$. The indices with
$\|a\alpha\|_{\T}<\delta$ start beyond $J$ and have successive gaps
greater than $J$. The sum of the lengths of these rows is at most
$N(1+\log N)/J$. Each remaining row has modulus at most $1/(2\delta)$.
Let $N$ and then $J$ tend to infinity.
\end{proof}

For $s\in\Z/b\Z$ define
\begin{equation}\label{dens}
 w_b(s)=\frac1b\#\{(a,c)\in(\Z/b\Z)^2:ac=s\}
       =\frac1b\sum_{g\mid\gcd(s,b)}g\varphi(b/g).
\end{equation}
The second formula groups $a$ by $\gcd(a,b)$. Thus $w_b(s)/b$ is the
law of the product of two independent uniform residues. In particular
$w_1=1$ and $w_b(s)\ge\varphi(b)/b>0$.

\begin{thm}\label{push}
The identity component $H^0$ has dimension $r_k$. The group $H/H^0$
is cyclic of order $b=b_k$, generated by the class of $\omega$.
Let $\lambda_s$ be Haar probability on $s\omega+H^0$. The limiting laws
of $\{n\omega\}$ under divisor and uniform sampling are, respectively,
\[
 \mu_k^\beta=\frac1b\sum_{s\bmod b} w_b(s)\lambda_s,\qquad
 \mu_k^1=\frac1b\sum_{s\bmod b}\lambda_s .
\]
The laws $\nu_k^\beta,\nu_k^1$ are their images under the same triangular
bijection. Every fixed half-open rectangular grid has limiting cell
probabilities given by these images.
\end{thm}
\begin{proof}
Choose $1,\theta_1,\ldots,\theta_{r_k}$ as a rational basis and clear
denominators to obtain $D\omega=a+C\theta$ with integral $a,C$ and
$C$ of full column rank. The multiples of $\theta$ are equidistributed
on their torus by geometric sums on characters. Thus the closure of
$\Z D\omega$ is $C\T^{r_k}=H^0$, a connected subtorus of finite index.
An integer character $m$ is trivial on $H^0$ exactly when
$m\cdot\omega\in\Q$. In integral torus coordinates that make $H^0$ a
coordinate subtorus, the remaining projection of $\omega$ is a rational
point. Its order is the least common multiple of its coordinate
denominators, also the order of the group of character values in
$\Q/\Z$. This group is $(G_k\cap\Q)/\Z$. Such coordinates follow by
integer row and column operations on $C$.

A character varying on $H^0$ has zero limiting mean by
Lemma~\ref{scalar}. On the component group a character of order $q$
has expectation $1/q$ at the product of two uniform residues, by first
averaging over the second residue. This proves the first formula by
density of trigonometric polynomials. Geometric sums give the second.

Expanding \eqref{iteration} yields the mutually inverse rules
\begin{equation}\label{shear}
 t_j=\left\{\sum_{i\le j}x^{j-i}u_i\right\},\qquad
 u_j=\left\{t_j-\sum_{i<j}x^{j-i}u_i\right\},\qquad t_j=\fr{nx^j}.
\end{equation}
The limiting measures can charge the boundary of a cell in the ambient
cube. Work on each component separately. Use a fundamental cube of
the subtorus in the integral coordinates above. On this cube every
successive fractional part cuts finitely many affine pieces. A
nonconstant affine expression meets a fixed boundary on a null set.
If an expression is constant on a piece, the half-open rule assigns
the whole relative interior to its correct cell. Zero-dimensional
components are evaluated pointwise. The restrictions of all the cell
indicators pulled back by \eqref{shear} are therefore continuous almost
everywhere on $H$. The empirical measures are supported on $H$, so
weak convergence there gives the asserted limits. The same argument
applies to continuous functions of the remainders.
\end{proof}

\begin{cor}\label{collision}
Both laws have the same support. They agree exactly when $b_k=1$.
If $\mathcal B_L$ is the partition into cubes of side $1/L$ and
$\nu$ denotes either law, then
\[
 C_k(L)=\sum_{B\in\mathcal B_L}\nu(B)^2\asymp_{x,k} L^{-r_k}.
\]
\end{cor}
\begin{proof}
All the weights in \eqref{dens} are positive. For $b_k>1$ a nontrivial
component character has different means and \eqref{shear} is invertible.
On every full-dimensional piece relative to a component the inverse
in \eqref{shear} has the same invertible triangular linear part. The
resulting measure has bounded piecewise constant density on finitely
many parallel $r_k$-dimensional affine pieces, using Euclidean volume
there. At rank zero it is atomic. At most $O(L^{r_k})$ cells have
positive mass and each has mass $O(L^{-r_k})$. Cauchy's inequality
gives the lower bound and the maximum cell mass gives the upper bound.
\end{proof}

\section{Recovering rational numerators}\label{sec:rat}

\begin{thm}\label{rational}
For $x=p/q$ reduced and $q\ge2$, the first marginal determines $q$.
At any depth $k\ge1$ uniform sampling gives mass $q^{-k}$ to every
digit word. Under divisor sampling, two positive numerators $p,p'$ prime
to the same $q$ give equal laws at depth $k$ precisely in the following
cases.
\begin{enumerate}
\item If $q$ is a prime power, all such numerators give equal laws.
\item If $q$ has at least two distinct prime divisors, equality holds
exactly when $p\equiv p'\pmod{q^{k-1}}$.
\end{enumerate}
Thus the sequence of all the weighted laws determines $p$ in the second
case. All positive integer multipliers give only zeros.
\end{thm}

\begin{proof}
Set $Q=q^k$. Iterating $p m_{j-1}=qm_j+h_j$ gives
\begin{equation}\label{word}
 n\equiv \sum_{j=1}^k q^{j-1}p^{-j}h_j\pmod Q.
\end{equation}
The inverses are taken modulo $Q$. Adding $Q$ to $n$ increases $m_j$
by $p^j q^{k-j}$ for $j\le k$ and preserves the digits. The congruence
then shows that the $Q$ residue classes give distinct words. The
weighted mass of the word corresponding to $n$ is $w_Q(n)/Q$ by
Lemma~\ref{scalar} on the finite cyclic group. All digits occur at
depth one.

For a prime $\ell$, a positive integer $c$ and
$v=\min(v_\ell(n),c)$, with $v_\ell(0)=\infty$, formula~\eqref{dens} gives
\begin{equation}\label{local}
 w_{\ell^c}(n)=
 \begin{cases}
 (v+1)(1-1/\ell),&v<c,\\
 1+c(1-1/\ell),&v=c .
 \end{cases}
\end{equation}
These values increase strictly with $v$. The weights multiply over
coprime moduli. For $q=\ell^a$ the first nonzero digit $h_j$ in
\eqref{word} gives valuation $a(j-1)+v_\ell(h_j)$, independent of $p$.
The zero word has truncated valuation $ak$.

Now let $q=\ell^a r$ with $r>1$ and $\ell\nmid r$. The first digit alone
has weights invariant under multiplication by any unit. Take $k\ge2$.
Among the words with
\[
 h_1=\ell^a,\qquad 0\le h_j<\ell^a\quad(2\le j\le k),
\]
each corresponding $n$ is prime to $r$. The maximum mass occurs at
$\ell^{ak}\mid n$ provided such a word exists. By \eqref{word}, for
$t=p^{-1}$ this is equivalent to
\begin{equation}\label{lift}
 P_h(t):=1+\sum_{j=2}^k\ell^{a(j-2)}r^{j-1}h_j t^{j-1}
       \equiv0\pmod{\ell^{a(k-1)}}.
\end{equation}
Solving successively modulo $\ell^a,\ell^{2a},\ldots$ fixes one new
digit each time with unit coefficient after division by the known
power of $\ell$. Hence there is a unique maximizing word and
$\ell\nmid h_2$. If the laws agree, the same word maximizes for
$t'=(p')^{-1}$. The polynomial divided difference of $P_h$ at $t,t'$
is $rh_2$ modulo $\ell$, a unit. Thus $t\equiv t'$ and
$p\equiv p'$ modulo $\ell^{a(k-1)}$. Combining the conclusions for
each $\ell\mid q$ proves necessity.

Conversely, if $p\equiv p'\pmod{q^{k-1}}$, multiply \eqref{word} by
$p$ and its counterpart by $p'$. The first terms coincide and all
other terms contain a factor $q$. Consequently $pn\equiv p'n'\pmod Q$
for the two residues representing the same word. Unit invariance in
\eqref{dens} proves sufficiency.
\end{proof}

For the second table the two residues modulo $36$ for $p=1$ are
$9,15$. For $p=5$ they are $21,27$. Using \eqref{local} for $4$ and
$9$ yields the four displayed counts. Under $x=1/2$, the words
$00,10,01,11$ have masses $8,2,4,2$ in units of $1/16$. They will
give the atomic example in Section~\ref{sec:distance}.

\section{Exact remainders and fixed precision}\label{sec:degree}

For an algebraic $x$ write its primitive minimal polynomial with
positive leading coefficient as
\[
 P(T)=a_0+a_1T+\cdots+a_dT^d,\qquad
 \frac{P(T)}{T-x}=\sum_{j=1}^d c_jT^{j-1},\qquad A=a_d=c_d.
\]
The coefficient $A$ counts possible next values. The integer
$g=\gcd(a_1,\ldots,a_d)$ controls the change in their probabilities.

\begin{thm}\label{degrees}
For transcendental $x$ both laws are uniform product measure at every
depth. For algebraic $x$ the collision exponent $r_k$ is
$\min(k,d-1)$. At depth $d$ the number of components is $b_d=g$.
The first $d-1$ remainders are independent uniform variables. For
either law, given the full preceding remainders, each subsequent
remainder has exactly $A$ possible values almost surely, spaced $1/A$
apart on the circle. Under uniform sampling these values have equal
probabilities. For $d\ge2$ the exact support at the first loss of
dimension determines $x$.
\end{thm}
\begin{proof}
The ranks follow by rational linear independence up to the first
polynomial relation. In full dimension \eqref{shear} preserves volume
by successive translations on the circle. An integer polynomial of
degree at most $d$ with rational value at $x$ differs from that value
by a rational multiple of $P$. The allowed multiples are exactly
$g^{-1}\Z$ by the integrality of the nonconstant coefficients.
Since $\gcd(a_0,g)=1$, the group of rational values is $g^{-1}\Z$.

For every $i\ge0$ one has
\begin{equation}\label{constraint}
 K_i=\sum_{j=1}^d c_j u_{i+j}
       =-\sum_{j=0}^d a_j m_{i+j}\in\Z .
\end{equation}
This follows by substituting $u_{i+j}=x m_{i+j-1}-m_{i+j}$.
We check that these congruences describe all permitted choices.
An integer character vanishes additively on $H$ modulo one exactly
when its polynomial in $x$ has integral value. Subtracting that
integer gives a polynomial divisible by $P$ in $\Z[T]$ by Gauss's
lemma. Thus the defining phase equations are generated by the shifts
$T^iP(T)$ up to the available degree, with $t_0=0$.
Under \eqref{shear} these become $K_i\in\Z$. Indeed the coefficient of any $u_l$ with $l\le i$ in the expanded
expression is $x^{i-l}P(x)=0$, and those of $u_{i+j}$ are $c_j$. These character equations
suffice by the torus coordinates in Theorem~\ref{push}.

Each extension therefore adds one equation with last coefficient $A$.
Its $A$ solutions form a translate of the order-$A$ subgroup of the
circle. Projection of the phase group onto the preceding phase group
is onto. Haar probability is uniform on the finite kernel in each
fibre, and the triangular change translates that fibre. The strictly
positive weights preserve all its choices almost everywhere.

At depth $d\ge2$ the support lies in finitely many parallel hyperplanes
\eqref{constraint} and contains a relatively open patch of one of them.
Finitely many hyperplanes with a different normal cannot cover that
patch. The common normal, normalized
to have last coordinate one, gives the coefficients of
$P(T)/(A(T-x))$. Each root of this monic polynomial has rational
minimal polynomial $P/A$. Dividing the latter by the former gives
$T-x$. This argument uses the exact normal and gives no finite
precision estimate.
\end{proof}

At depth $d$ the character $\chi(t)=\sum_{j=1}^d(a_j/g)t_j\bmod 1$
has $\chi(\omega)=-a_0/g\bmod 1$. Since $\gcd(a_0,g)=1$, it separates
the $g$ components. Substituting \eqref{shear} gives
$\chi(t)=K_0/g\bmod 1$. Thus on component $s$ we have
$K_0\equiv-a_0s\pmod g$, and unit invariance gives the density
$w_g(K_0)$ relative to uniform sampling. Multiple branches can occur with no change of law at any depth.

\begin{prop}\label{density}
For algebraic $x$ let $S$ be the set of primes dividing $g$. For
transcendental $x$ take $S=\varnothing$. The two laws on infinite
remainder sequences are mutually absolutely continuous. For
$D_k=d\nu_k^\beta/d\nu_k^1$ one has
\begin{equation}\label{moment}
 \int D_k^2\,d\nu_k^1
  =\sum_{q\mid b_k}\frac{\varphi(q)}{q^2}
  =\prod_{\ell^a\parallel b_k}
      \left(1+\frac{1-\ell^{-a}}{\ell}\right)
  \longrightarrow \prod_{\ell\in S}(1+\ell^{-1}).
\end{equation}
The densities have a uniform positive lower bound. They have a
uniform upper bound exactly when $S=\varnothing$.
\end{prop}
\begin{proof}
For algebraic $x$, the equation $P(x)=0$ and $\gcd(a_0,g)=1$ express
$1/g$ as an integer polynomial in $x$ of degree at most $d$.
Conversely, if $\ell f(x)=1$ with integral $f$, then $P$ divides
$\ell f-1$ over $\Z$. Modulo $\ell$ the polynomial $P$ must be a
nonzero constant. Thus the primes invertible in $\Z[x]$ are exactly
$S$. A reduced rational element of this ring gives the reciprocal
of its denominator by B\'ezout's identity. It follows that
$\Z[x]\cap\Q=\Z[1/g]$, every prime in $b_k$ belongs to $S$ and
$g^j\mid b_{jd}$. For transcendental $x$ all $b_k=1$.

The density on the component group is $w_{b_k}$. Parseval's identity
with normalized counting measure gives \eqref{moment}, since each
of the $\varphi(q)$ characters of order $q$ has mean $1/q$.
The component orders divide the successive orders. The prime power
formula follows by a geometric sum and gives the indicated limit.
The lower bound in \eqref{dens} is at least
$\prod_{\ell\in S}(1-1/\ell)>0$. In contrast, the density on component
zero has a factor $1+v_\ell(b_k)(1-1/\ell)$ for each $\ell\in S$
dividing $b_k$.

The finite laws are consistent under projection. On the uniform
sequence space, the pullbacks of $D_k$ form a martingale bounded
in $L^2$ by \eqref{moment}. Its $L^2$ limit integrates on every
cylinder to the weighted probability of that cylinder. The uniform
lower bound persists in the limit, proving equivalence.
\end{proof}

For $b_k=2$ the component masses become $3/4,1/4$. The integral of
$(D_k-1)^2$ against the uniform law is $1/4$. Interchanging the laws
in this calculation gives $1/3$.

\begin{thm}\label{mesh}
For each integer $L\ge2$ set
\[
 x_L=\frac{1+\sqrt{1+4L^2}}{2L}.
\]
This quadratic irrational has the following property under either
sampling rule. For any prescribed sequence of offsets $\alpha_j$,
the indices $\fl{L\fr{u_j+\alpha_j}}$ are independent and uniform on
$\{0,\ldots,L-1\}$ in the limiting law. In particular any finite
family of partitions with rational cut points admits one quadratic
irrational whose records agree at all depths with those of every
transcendental multiplier.
\end{thm}
\begin{proof}
The discriminant of $LT^2-T-L$ lies strictly between $(2L)^2$ and
$(2L+1)^2$. Here $A=L$ and $g=1$. Proposition~\ref{density} gives
$b_k=1$ for all $k$, and Theorem~\ref{degrees} gives uniform $u_1$.
Given all the previous values, exactly one of the $L$ equiprobable
next values lies in each half-open translated bin. Conditioning
successively proves the assertion. A common refinement by equal
intervals deals with finitely many rational cuts.
\end{proof}

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[x=3.43cm,y=3.43cm,font=\small]
\foreach \pos/\lab in {0/{\sqrt2},1.37/{x_2=(1+\sqrt{17})/4},2.74/{\text{transcendental }x}}{
 \begin{scope}[shift={(\pos,0)}]
  \ifdim\pos pt>2pt \fill[sea!14] (0,0) rectangle (1,1);\fi
  \draw[black!30,densely dashed] (0,.5)--(1,.5) (.5,0)--(.5,1);
  \draw[ink,thin] (0,0) rectangle (1,1);
  \node[below left,font=\scriptsize] at (0,0) {$0$};
  \node[below,font=\scriptsize] at (1,0) {$1$};
  \node[left,font=\scriptsize] at (0,1) {$1$};
  \node[below] at (.5,-.10) {$\lab$};
 \end{scope}
}
\draw[sea,line width=1.1pt] (0,1)--({1/sqrt(2)},0)
 ({1/sqrt(2)},1)--(1,{2-sqrt(2)});
\pgfmathsetmacro{\slope}{(sqrt(17)-1)/4}
\begin{scope}[shift={(1.37,0)}]
 \draw[sea,line width=1.1pt] (0,.5)--({.5/\slope},0)
 (0,1)--(1,{1-\slope}) ({.5/\slope},1)--(1,{1.5-\slope});
\end{scope}
\end{tikzpicture}
\caption{Two remainders, with $u_1$ horizontal. Lines show the closures
of the positive-length pieces. Each of the four bins has mass $1/4$
in the middle and right panels, although only the right panel has area.
After refinement to quarters, the lower left cell has mass zero in
the middle panel and $1/16$ in the right panel.
In the left panel the lower left bin has mass $1/2-1/(2\sqrt2)$.}
\label{fig:two}
\end{figure}

\begin{ex}\label{twoseg}
For $x=\sqrt2$ the second remainder is $\{-\sqrt2\,u_1\}$.
On the lower left half-size bin, $1/(2\sqrt2)<u_1<1/2$ up to
endpoints. A bin of side $1/L$ at the origin has zero mass for
$L\ge3$, since $0\le\sqrt2\,u_1+u_2<1$ there. The sum of squared
cell masses is nevertheless of order $L^{-1}$. For $x_2$ in
Figure~\ref{fig:two}, the second coordinate solves
$u_2+(x_2-1/2)u_1\in\frac12\Z$. Its two choices have equal probability.
\end{ex}

Two further limitations concern the depth and the number of queries.
For fixed $k$, $2^{1/(k+1)}$ has degree $k+1$ by Eisenstein's criterion.
Its first $k$ exact remainders have uniform product law. For every
irrational $x$, any finite experiment querying $\fl{ax}$ at integers
$a$, even chosen successively from previous integer answers, gives
identical answers throughout some neighborhood of $x$. Each nonzero
query is away from a discontinuity and the zero query is constant.
Such a neighborhood contains rationals, quadratic irrationals and
transcendentals. This statement concerns integer answers. Retaining
all the labelled quotients $\fl{nx}$ recovers $x$ by division by $n$
and passage to the limit.

\section{Finite exclusions and shared starting points}

A single observation can exclude a prescribed finite class of
polynomials. We use the height $\max_i |a_i|$ of an integer polynomial.

\begin{prop}\label{cert}
Let $d,H\ge1$ be integers and $C_d=d(d+1)/2$. If a starting point of
positive weight gives
\begin{equation}\label{box}
 0\le u_j<\frac1{4C_dH^2}\quad(j<d),\qquad
 \frac1{4H}\le u_d<\frac1{2H},
\end{equation}
then $x$ is a root of no integer polynomial of degree exactly $d$
and height at most $H$. Such a point exists for every pair $(d,H)$
if and only if $x$ is transcendental.
\end{prop}
\begin{proof}
For a putative relation choose the sign so that $1\le A\le H$.
Identity~\eqref{constraint} holds for every vanishing polynomial.
For $x\ge1$ use $c_1=-a_0/x$ and
$c_j=(c_{j-1}-a_{j-1})/x$ to bound $|c_j|\le jH$.
For $0<x\le1$ use $c_d=A$ and $c_j=a_j+xc_{j+1}$ to obtain
$|c_j|\le(d-j+1)H$. In both cases $\sum|c_j|\le C_dH$.
The first $d-1$ terms contribute less than $1/(4H)$ in absolute
value. The last belongs to $[1/(4H),1/2)$. Their sum lies strictly
between zero and $3/4$, contradicting integrality.
For transcendental $x$ the limiting mass of the box is
$(4C_dH^2)^{1-d}/(4H)>0$. Conversely a minimal polynomial rules out
its own box.
\end{proof}

\begin{ex}
For $d=H=3$ the first two cutoffs are $1/216$, and the last
interval is $[1/12,1/6)$. Here are two certificates. Each row lists
the integers $\fl{10^6u_j}$.
\begin{center}
\begin{tabular}{@{}crrrrr@{}}
\toprule
$x$&$n$&$\beta(n)$&$j=1$&$j=2$&$j=3$\\
\midrule
$\ee$&109393&2&4060&2792&103043\\
$\pi$&186747&6&3279&2786&110091\\
\bottomrule
\end{tabular}
\end{center}
For instance the quotients in the first row are $297361$, $808311$
and $2197217$. To check it, truncate $\sum 1/j!$ after $j=48$ with
tail at most $1/(48\cdot48!)$. In the second row use the alternating
series with 48 terms in each arctangent of
$\pi=16\arctan(1/5)-4\arctan(1/239)$, bounding each tail by its
first omitted term. These computations require no transcendence
theorem for the two constants.
\end{ex}

\begin{ex}[A record at every prescribed height]
Let $x=\sum_{j\ge1}10^{-j!}$ and let $p/q$ be its $J$th truncation.
Here $q=10^{J!}$ and $0<x-p/q<2q^{-J-1}$. For given $d,H$ take
$J\ge d+1$ so large that
\[
 q>24H,\qquad 8q^{d-J-1}<1/(8C_dH^2).
\]
Set $r=\ceil{q/(3H)}$. The congruences $3\mid t$ and
$t p^d\equiv r\pmod q$ have a solution in $(q,4q]$ since $3p$ is
prime to $q$. Use $n=tq^{d-1}$, which has positive weight.
For $p/q$ the first $d-1$ multiplications are exact integers and
the last remainder is $r/q\in[1/(3H),3/(8H))$. As long as the earlier
quotients agree, replacing $p/q$ by $x<1$ increases the input to
each floor by less than $8q^{d-J-1}$. Induction preserves the
quotients and puts the record in \eqref{box}. This is the classical
Liouville approximation used to construct the finite observations.
\end{ex}

\subsection{Several multipliers}
The same starting integer can enter several branches. For a list
$x_1,\ldots,x_s>0$, take one node for each formal monomial of total
degree at most $D$. Give each nonconstant monomial one parent by
deleting a factor $x_j$. Start with $m_1=n$ at the constant node,
where the subscript denotes the monomial $1$. Along an edge from
$v$ to $w=vX_j$ record
$m_w=\fl{x_jm_v}$ and $u_w=x_jm_v-m_w$. Only the $u_w$ are retained.

\begin{prop}\label{multi}
Let $r_D^*$ be the exponent of the reciprocal collision probability
for the joint record, computed as in Corollary~\ref{collision}. Then
\[
 1+r_D^*=\dim_\Q\Span\{x^\alpha:|\alpha|\le D\},\qquad
 \lim_{D\to\infty}\frac{\log(1+r_D^*)}{\log D}
    =\operatorname{trdeg}_{\Q}\Q(x_1,\ldots,x_s).
\]
The exponent is independent of the parent choices.
\end{prop}
\begin{proof}
Write $X_v$ for the value of the monomial at $v$. The errors
$z_v=nX_v-m_v$ satisfy $z_1=0$ and $z_w=x_jz_v+u_w$.
Thus the phases $\fr{nX_w}$ and remainders are related by the same
triangular construction in increasing degree. The character proof
and the piecewise affine argument of Section~\ref{sec:law} apply
to the vector of monomial values, giving the first equality.

Choose a maximal algebraically independent sublist $y$ of length $t$.
Its monomials give the lower bound $\binom{D+t}{t}$. The generated
field is a finite extension of $\Q(y)$, of degree $m$ say.
In a basis containing $1$, write the multiplication matrices for the
$x_j$ over a common polynomial denominator $B(y)$. Bound the degrees
of all numerators and $B$ by $C$. On putting all products of length
at most $D$ over $B^D$, each coordinate has numerator of degree at
most $CD$. This gives the upper bound $m\binom{CD+t}{t}$ and the limit.
\end{proof}

For transcendental $x$, both $x$ and $x^2$ separately give independent
uniform sequences. For the pair, powers from $0$ through $2D$ occur
and $r_D^*=2D$. For the pair $(x,1/(2x))$ the product already gives
the rational value $1/2$ at degree two. Thus the separate marginal
laws can also miss a change of weights in the joint experiment.

\section{A distance integral for two independent records}\label{sec:distance}

Let $U,V$ be independent with the same law $\nu=\nu_k^\beta$. On the
slit plane $\C\setminus(-\infty,0]$ put
\[
 H_\nu(s)=\E\frac{1}{s+\|U-V\|_2^2}.
\]
The Euclidean distance is taken between representatives in the cube.
The integral is a further observation of the law. Its singularities
refer to the variable $s$ of this integral. The connection
\eqref{conn} has not acquired additional punctures. We write
$f\equiv g$ when $f-g$ extends holomorphically across zero, using
principal branches initially.

\begin{thm}\label{distance}
For $r=r_k=0$ and distinct atoms of masses $p_i$,
$H_\nu(s)\equiv(\sum_i p_i^2)/s$. For $r>0$ there are real constants
$B_0,\ldots,B_r$ with $B_0>0$ and $B_1<0$ such that, for some $b>0$,
\begin{equation}\label{covar}
 H_\nu(s)\equiv\frac12\sum_{j=0}^r B_j I_{(r+j)/2}(s),\qquad
 I_p(s)=\int_0^b\frac{t^{p-1}}{s+t}\,dt .
\end{equation}
The first nonholomorphic term has exponent $r/2-1$, with a logarithm
for even $r$. The next term has exponent $(r-1)/2$, with a logarithm
for odd $r$. Both coefficients are nonzero. The same conclusions hold
under uniform sampling.
\end{thm}

\begin{proof}
The atomic case follows by separating equal from unequal pairs.
For $r>0$ combine the pieces from Corollary~\ref{collision} in each
distinct affine plane into a compactly supported piecewise constant
density $g_l$ in Euclidean coordinates on that plane. There are only
finitely many parallel planes. Pairs from different planes have
distance bounded away from zero and contribute a holomorphic germ.
Pairs in the same plane contribute the following unnormalized density
in the common space of difference vectors.
\[
 C(w)=\sum_l\int_{\R^r}g_l(y)g_l(y-w)\,dy .
\]
We give the local polynomial argument since a bound on collision
probabilities alone would not give \eqref{covar}.

For two fixed polytopes, their overlap after translation by $w$ is
described by fixed facet normals and right hand sides affine in $w$.
Every choice of $r$ independent active normals gives an affine
candidate vertex. Feasibility and all vertex--facet incidences are
fixed on each open chamber cut out by the finitely many resulting
affine tests. In a full-dimensional intersection, order the vertices
once and triangulate recursively by coning from the first vertex to
the facets missing it. The same construction on faces gives a fixed
list of simplices throughout the chamber. The volume of each is a
determinant of degree at most $r$ with constant sign there. Empty or
lower-dimensional overlaps give zero. Decomposing the densities
into their constant pieces proves the assertion for $C$.

Choose $\sqrt b$ smaller than all positive distances to chamber walls
from zero and smaller than all distances between distinct planes,
ignoring empty lists. Locally the chambers are cones. Hence for
$0<\rho<\sqrt b$, with surface measure on the unit sphere,
\[
 \int_{S^{r-1}} C(\rho\theta)\,d\theta
     =\sum_{j=0}^r B_j\rho^j,\qquad
 B_0=|S^{r-1}|\sum_l\|g_l\|_2^2.
\]
For $r=1$ the sphere has its two counting masses. The constant term
uses continuity of translations in $L^2$. For the linear term use
\[
 C(0)-C(\rho\theta)=\tfrac12\sum_l
     \|g_l-g_l(\,\cdot-\rho\theta)\|_2^2 .
\]
On almost every line parallel to $\theta$ a section is a step function
with finitely many jumps. The squared difference integrated on that
line, divided by $\rho$, tends to the sum of squared jumps. It is bounded
by a constant depending only on the maximum number and size of the jumps,
since a change is confined to intervals of length $\rho$ at the jumps.
All projected supports lie in balls of fixed radius. Dominated convergence
applies to the lines and directions. A nonzero compactly supported
density has nonzero jumps on a positive measure of lines, which proves
$B_1<0$. For the corresponding covariogram argument for sets
see~\cite{Gal}.

Polar integration and $t=\rho^2$ give \eqref{covar}. The region at
distance at least $\sqrt b$ has an ordinary convergent power series
at zero. Finally,
\[
 I_1\equiv-\log s,\qquad I_{1/2}\equiv\pi s^{-1/2},\qquad
 I_{p+1}=\frac{b^p}{p}-sI_p .
\]
The first two identities follow from the logarithm and arctangent
integrals. The recurrence proves all assertions, including the two
nonzero terms.
\end{proof}

\subsection{Three computations at depth two}
For $x=1/2$ the four masses in Section~\ref{sec:rat} give squared
distances $0,1/4,1/2$ with probabilities $88,120,48$ in units of
$1/256$. The entire expression is
\[
 H_\nu(s)=\frac{11}{32s}+\frac{15}{32(s+1/4)}
                          +\frac{3}{16(s+1/2)} .
\]
For $x=\sqrt2$, the two segments in Figure~\ref{fig:two} lie on
parallel lines at distance $1/\sqrt3$. Their horizontal lengths are
$1/\sqrt2$ and $1-1/\sqrt2$. The within-segment contribution for
length $l$ is
\[
 2\int_0^l\frac{l-u}{s+3u^2}\,du
 =\frac{2l}{\sqrt{3s}}\arctan\!\left(l\sqrt{3/s}\right)
   -\frac13\log\frac{s+3l^2}{s}.
\]
The sum gives
$H_\nu(s)\equiv\pi/\sqrt{3s}+(2/3)\log s$.

For every transcendental $x$ the difference density is
$(1-|y_1|)(1-|y_2|)$ on $[-1,1]^2$. The density of the squared
distance on $0<t<1$ is
\[
 \frac12\int_0^{2\pi}
 (1-\sqrt t\,|\cos\theta|)(1-\sqrt t\,|\sin\theta|)\,d\theta
 =\pi-4\sqrt t+t .
\]
Thus $H_\nu(s)\equiv-\pi\log s+4\pi\sqrt s+s\log s$.
These formulas distinguish the dimensions using the exact laws.
At fixed depth $k$ the multiplier $2^{1/(k+1)}$ has the very same
integral as a transcendental multiplier. Conversely, at fixed mesh
the middle and right panels of Figure~\ref{fig:two} have the same
binary word probabilities at every depth. Their depth-two integrals have
different leading singularities.

\section*{Reproducibility}
The ancillary program \texttt{halves.py} checks the opening comparison
using exact bounds and counts the two events for finitely many
starting integers. The program \texttt{verify\_floors.py} tests
residue distributions, digit recovery, translated grids and finite
exclusions. It also gives numerical checks of the distance integrals.
The limiting statements rely on the proofs above. Run
\texttt{python3 -IB anc/run.py} from the extracted source directory.
The output is in \texttt{anc/verification.txt}.

\section*{Research direction, AI assistance and human review}
Rui Hao directed the research on the complex geometry of integers. He selected the comparison of halves and quarters to illustrate the effect of observation precision on the information retained by iterated floors.

OpenAI's ChatGPT and Codex assisted with the mathematical arguments, proof review, verification programs, computations and preparation of the manuscript. AI tools generated most of the English text.

Rui Hao has reviewed and understood parts of this work without independently checking every proof. He has authorized public posting of this version.

\smallskip
\noindent\textit{Rights notice.} HEX NOAI 1.0. No permission is granted
to use this manuscript for training or fine-tuning AI models without
the rights holder's express written consent.

\end{document}